\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\DisableLigatures[-]{encoding = T1, family = tt*}
\usepackage{placeins}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Complete existence spectra for six families of group divisible designs and uniform 4-frames},
  pdfauthor={Christopher Nelson}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\file}[1]{\nolinkurl{#1}}
\newcommand{\cmd}[1]{\texttt{\detokenize{#1}}}
\newcommand{\giturl}[2]{\href{https://github.com/cbnnexus/#1/tree/#2}{\footnotesize\nolinkurl{#2}}}
\newcommand{\sha}[1]{{\footnotesize\nolinkurl{#1}}}

\title{\textbf{Complete existence spectra for six families of group divisible designs and uniform $4$-frames}}
\author{Christopher Nelson\\
\small Multitude Observatory --- Multipass AI LLC\\
\small ORCID: \href{https://orcid.org/0009-0008-1359-2574}{0009-0008-1359-2574}}
\date{25 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We resolve all remaining possible exceptions in six existence theorems for index-one group divisible designs (GDDs) and uniform $4$-frames. First, we give explicit finite constructions for all $82$ open types on three lists of Abel, Britz, Bunjamin and Combe: $17$ types $2^t 5^s$ ($t+s\ge 7$), $14$ types $4^t 7^s$ ($\max(t,s)\ge 4$), and $51$ types $2^t 8^s$ ($t,s\ge 2$), while restoring the point-degree condition $2t+8s\ge 32$ (excluding $2^5 8^2$) omitted from the wording of Theorem~14 in the proof copy of the third paper. Independent Lean~4.37.1 proofs of the $17$ finite $2^t 5^s$ designs and the $51$ finite $2^t 8^s$ designs are registered at Palomar (\texttt{PALOMAR-2026-12-22-000207} and \texttt{PALOMAR-2026-12-24-000195}). Second, for block size five, we construct a $5$-GDD of type $12^5 4^1$, closing Theorem~3.2 of Forbes (2023), and we settle the uniform $5$-GDD spectrum of Forbes (2023, Theorem~1.2) for all $u\ge 6$ via $27$ finite positive designs (crediting Ling's 1996 thesis for $22^{11}$), the determinant exclusion of $2^{11}$, and a computer-assisted proof that $A(30,8,5)=41$ excluding $2^{15}$; type $10^5$ ($u=5$) remains open. Third, we settle all $1{,}922$ possible exceptions in Stinson (2023, Theorem~4.1) for uniform $4$-frames of type $h^u$: eight finite seed frames ($6^7$, $6^{23}$, $6^{27}$, $6^{39}$, $6^{47}$, $18^{23}$, $18^{27}$, $36^{12}$), a universal $18$-block recipe giving $(6q)^7$ for every $q>1$ coprime to $6$, Rees--Stinson inflation for $u\in\{23,27,39,47\}$, and explicit attribution of $6^{35}$ and $18^{15}$ to Forbes (2021, 2023) via weight three, with all overlap against Forbes's $5$-GDD theorem separated. Compact seeds and a standard-library Python verifier that rebuilds and pair-checks every finite design and regenerates the $29$ mod-$5$ colour profiles for $A(30,8,5)=41$ are attached. The $29$ profiles are exhausted by compiled C++17 searches: two separate implementations are pinned by Git commit, a third independent program covers Profiles~2--28, and Profiles~0 and~1 rest on the two pinned implementations together with a line-by-line code audit and re-runs (with no third search). All work was performed by AI models; no person has checked the mathematics.
\end{abstract}

\section{Definitions and main results}\label{sec:intro}

\begin{definition}\label{def:gdd}
Let $V$ be a finite set of $v$ points partitioned into nonempty subsets called \emph{groups}, and let $k\ge 2$ be an integer. A \emph{$k$-GDD} (group divisible design of block size $k$ and index $\lambda=1$) on this partition is a collection $\mathcal B$ of $k$-subsets of $V$, called \emph{blocks}, such that every unordered pair of points from distinct groups lies in exactly one block and every pair from the same group lies in zero blocks. If there are $u_i$ groups of size $g_i$ for $1\le i\le r$, we say the design has \emph{type} $g_1^{u_1} g_2^{u_2}\cdots g_r^{u_r}$. A design of type $g^u$ is \emph{uniform}.
\end{definition}

\begin{definition}\label{def:frame}
A \emph{uniform $4$-frame} (of index $\lambda=1$) of type $h^u$ is a $4$-GDD of type $h^u$ whose block set $\mathcal B$ can be partitioned into \emph{holey parallel classes} (or \emph{rounds}), each of which partitions the complement of one group, called its \emph{hole}.
\end{definition}

\begin{definition}\label{def:cwc}
For positive integers $v,d,k$, write $A(v,d,k)$ for the maximum number of binary vectors of length $v$ and Hamming weight $k$ at pairwise Hamming distance at least $d$. At $d=2k-2$, two supports intersect in at most one point, so $A(v,2k-2,k)$ is the maximum number of $k$-subsets of a $v$-set covering every unordered pair at most once.
\end{definition}

\begin{theorem}[Combined spectrum theorem]\label{thm:combined}
All designs and frames below have index one, and $t,s,g,u,h,m$ denote integers.
\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=2.2em]
\item \emph{Mixed $4$-GDDs of type $2^t 5^s$:} For $t,s\ge 0$ with $t+s\ge 7$, a $4$-GDD of type $2^t 5^s$ exists if and only if $t+s\equiv 1\pmod 3$, $s\equiv 0,1\pmod 4$, and $(t,s)\ne (6,1)$.
\item \emph{Mixed $4$-GDDs of type $4^t 7^s$:} For $t,s\ge 0$ with $\max(t,s)\ge 4$, a $4$-GDD of type $4^t 7^s$ exists whenever $t+s\equiv 1\pmod 3$ and $s\equiv 0,1\pmod 4$.
\item \emph{Mixed $4$-GDDs of type $2^t 8^s$:} For $t,s\ge 2$, a $4$-GDD of type $2^t 8^s$ exists if and only if $t+s\equiv 1\pmod 3$, $2t+8s\ge 32$, and $(t,s)\ne (4,3)$.
\item \emph{$5$-GDDs of type $g^5 m^1$:} For positive integers $g,m$ with $g\equiv m\equiv 0\pmod 4$ and $m\le 4g/3$, a $5$-GDD of type $g^5 m^1$ exists.
\item \emph{Uniform $5$-GDDs for $u\ge 6$ and $A(30,8,5)=41$:} For $g\ge 1$ and $u\ge 6$, a $5$-GDD of type $g^u$ exists if and only if $4\mid g(u-1)$, $20\mid g^2 u(u-1)$, and $(g,u)\notin\{(2,11),(2,15)\}$. Moreover, $A(30,8,5)=41$.
\item \emph{Uniform $4$-frames:} For $u\ge 5$ and $h\ge 1$, a $4$-frame of type $h^u$ exists if and only if $h\equiv 0\pmod 3$ and $h(u-1)\equiv 0\pmod 4$.
\end{enumerate}
\end{theorem}

\paragraph{What was known.}
Each part builds directly on a published spectrum theorem that left a finite list of possible exceptions:
\begin{itemize}[nosep,leftmargin=1.8em]
\item Part~(I): Abel, Britz, Bunjamin and Combe~\cite[Theorem~5.1]{AB25} left $17$ possible exceptions (and proved $(6,1)$ impossible).
\item Part~(II): Abel, Britz, Bunjamin and Combe~\cite[Theorem~4.1]{AB47} left $14$ possible exceptions.
\item Part~(III): Abel, Britz, Bunjamin and Combe~\cite[Section~2, Lemmas~7--13 and Theorem~14]{AB28} left $51$ possible exceptions (and proved $(4,3)$ impossible). The wording of Theorem~14 in the proof copy omits the feasibility condition $2t+8s\ge 32$ from Theorem~1(4) of~\cite{AB28}, which excludes $(5,2)$. The subsequent paper~\cite{wang} treats groups of sizes $4$ and $10$ and gives examples on at most $54$ points, whereas all $82$ types in Parts~(I)--(III) have $68\le v\le 152$.
\item Part~(IV): Forbes~\cite[Theorem~3.2]{forbes2023} left only $(g,m)=(12,4)$.
\item Part~(V): Forbes~\cite[Theorem~1.2]{forbes2023} (building on Wei and Ge~\cite{weige}) left $29$ possible exceptions: $10^5$ (at $u=5$, which remains open and outside Part~(V)), $2^{15}$, and $27$ further types with $u\ge 6$. Among those $27$, existence of $22^{11}$ had already been proved by Ling~\cite[Ch.~3, Lemma~88, pp.~101--102]{ling} and was overlooked in the list; we credit Ling for $22^{11}$ and claim no new contribution for it. For $A(30,8,5)$, Brouwer's live table~\cite{brouwer} lists $41^{\mathrm{Bl}}\text{--}42$, with the lower bound $41$ due to Bluskov~\cite{bluskov}. As related work on adjacent parameters, Krenzke~\cite{krenzke} (24 December 2026) posted Lean~4 proofs of constant-weight upper bounds including $A(29,8,5)\le 38$ (improving Brouwer's $36^{\mathrm{Bl}}\text{--}39$), with no entry for $(30,8,5)$; the second Johnson bound $\lfloor\frac{30}{25}A(29,8,5)\rfloor = 45$ does not improve $A(30,8,5)\le 42$.
\item Part~(VI): Stinson~\cite[Theorem~4.1, p.~81]{stinson} left $1{,}922$ possible exceptions. Two of them, $6^{35}$ and $18^{15}$, follow immediately by Rees and Stinson's weight-$3$ construction~\cite[Construction~2.3]{rees} from the $5$-GDDs of types $2^{35}$ (Forbes~\cite[Lemma~4.1]{forbes2021}) and $6^{15}$ (Forbes~\cite[Theorem~2.1]{forbes2023}); we credit Forbes and Rees--Stinson for both and claim no new contribution for them. Likewise, $378$ of the listed cases in parts~(2c) and~(2d) of Stinson's theorem already follow by weight three from the positive part of Forbes~\cite[Theorem~1.2]{forbes2023} and Wei--Ge~\cite{weige}; we separate that overlap explicitly in Section~\ref{sec:frames}.
\end{itemize}

\paragraph{What is new and what is omitted.}
We supply explicit finite witnesses for all $82$ open mixed $4$-GDDs, for $12^5 4^1$, for the $26$ open positive uniform $5$-GDDs with $u\ge 6$ (plus an alternative certificate for Ling's $22^{11}$), and for eight seed $4$-frames ($6^7, 6^{23}, 6^{27}, 6^{39}, 6^{47}, 18^{23}, 18^{27}, 36^{12}$), together with a universal $18$-block $(6q)^7$ frame construction for all $q>1$ with $\gcd(q,6)=1$, explicit Rees--Stinson inflations closing all remaining cases of Stinson's Theorem~4.1, and the computer-assisted proof that $A(30,8,5)=41$ (hence no $5$-GDD of type $2^{15}$).
Three resolvable $5$-BIBDs on $345,465,645$ points were omitted from our contributions because Adam Karabatakis~\cite{kar} posted schedules on the same date (20 December 2026); we make no inference about precedence or verification of that deposit. Two unrelated constant-weight packing bounds, $A(33,10,6)=31$ (for which Krenzke~\cite{krenzke} independently posted a Lean~4 proof on 24 December 2026) and $A(52,14,8)=27$, are deferred to a separate paper so that every result here serves one of the six closed design/frame lists and remains compact to check. Live searches on 25 December 2026 across arXiv \texttt{math.CO}, Hexagon, Palomar, Brouwer's table, DataCite, OpenAlex and GitHub found no competing settlements of any case in Theorem~\ref{thm:combined}; paywalled or unindexed prior work cannot be ruled out, and we make no claim of priority.

\section{Mixed group divisible designs with block size four}\label{sec:mixed}

\subsection{Necessity and the two small obstructions for $2^t 8^s$}
In a $4$-GDD of type $a^t b^s$ on $v=at+bs$ points, each point in a group of size $g$ occurs in $(v-g)/3$ blocks, because every block containing it covers three external neighbours. In each of Parts~(I)--(III), $a\equiv b\not\equiv 0\pmod 3$, so $3\mid (v-g)$ forces $t+s\equiv 1\pmod 3$. The total block count $N$ satisfies
\[
6N = \binom{v}{2} - t\binom{a}{2} - s\binom{b}{2}
   = a^2\binom{t}{2} + abts + b^2\binom{s}{2}.
\]
When $a$ is even and $b$ is odd (Parts~(I) and~(II)), $2\mid b^2\binom{s}{2}$ forces $\binom{s}{2}$ even, i.e., $s\equiv 0,1\pmod 4$.

For type $2^t 8^s$ with $t,s\ge 2$, a point in one group of eight must meet the eight points of another group of eight in eight distinct blocks. Thus $(v-8)/3\ge 8$, i.e., $v=2t+8s\ge 32$. Under $t,s\ge 2$ and $t+s\equiv 1\pmod 3$, the inequality $2t+8s = 2(t+s)+6s\ge 32$ is equivalent to $t+s\ge 7$ with $(t,s)=(5,2)$ removed ($2\cdot 5+8\cdot 2=26<32$). Indeed, $t+s=4$ allows only $(2,2)$ ($v=20$); $t+s=7$ requires $s\ge 3$; and every $t+s\ge 10$ satisfies $2(t+s)+6s\ge 32$.

For $(t,s)=(4,3)$, each point in a group of eight has degree $(32-8)/3=8$. Every block through one fixed group of eight must meet both other groups of eight (there are $8\cdot 8=64$ such blocks, exhausting all incidences of every point in all three large groups). The remaining $68-64=4$ blocks would therefore form a $4$-GDD of type $2^4$. Labelling each small group by $\{0,1\}$, the first two groups yield all four ordered pairs as cells of a $2\times 2$ array, in which each of the last two coordinates must alternate along every row and column; hence the last two coordinates are everywhere equal or everywhere complementary, missing two required pairs. This gives an elementary proof of the exclusion in~\cite[Lemma~8]{AB28}.

\begin{lemma}\label{lem:mixed82}
Every entry in Table~\ref{tab:mixed} admits an index-one $4$-GDD of the stated type.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:combined}\textup{(I)--(III)} assuming Lemma~\ref{lem:mixed82}]
For Parts~(I) and~(II), Theorem~5.1 of~\cite{AB25} and Theorem~4.1 of~\cite{AB47} establish existence outside the first two panels of Table~\ref{tab:mixed}, and~\cite{AB25} excludes $(6,1)$. For Part~(III), apply Lemmas~7--13 and Table~1 of~\cite{AB28} to feasible pairs $(t,s)$ with $t,s\ge 2$, $t+s\equiv 1\pmod 3$, $v=2t+8s\ge 32$, and $(t,s)\ne(4,3)$. For $32\le v\le 62$, there are $23$ such pairs: Lemmas~7 and~8 supply $19$, Lemma~9 adds $(17,2),(13,3)$ at $v=50$ and $(23,2)$ at $v=62$, and Lemma~10 adds $(7,6)$ at $v=62$. For $68\le v\le 98$, taking $v\in\{68,74,80,86,92,98\}$, $t=v/2-4s$, and $2\le s\le\lfloor(v-4)/8\rfloor$, and omitting $s$ in $\{6\},\{5\},\{5\},\{9\},\{9\},\{2,3,4,9,10\}$ respectively (all ten omitted pairs are supplied by Lemmas~9--11 of~\cite{AB28}), yields $41$ pairs. Lemma~13 covers $104\le v\le 152$ apart from the $10$ listed pairs, and Lemma~12 covers all $v\ge 158$. Lemma~\ref{lem:mixed82} supplies all $51$ missing positive types, and the counts above prove necessity.
\end{proof}

\begin{table}[p]
\centering
\caption{All $82$ finite $4$-GDD witnesses. Each entry $(t,s)_N$ gives the numbers of small and large groups and, as a subscript, the block count $N$.}\label{tab:mixed}
\medskip
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{rl}
\toprule
$v$ & $(t,s)_N$\\
\midrule
\multicolumn{2}{l}{\textbf{Type $2^t 5^s$ (17 designs, 10,702 blocks; Palomar \texttt{PALOMAR-2026-12-22-000207})}}\\
68 & $(4,12)_{359}$\\
71 & $(23,5)_{402}\quad (13,9)_{397}\quad (3,13)_{392}$\\
83 & $(29,5)_{554}$\\
86 & $(23,8)_{592}$\\
89 & $(22,9)_{634}\quad (12,13)_{629}\quad (2,17)_{624}$\\
92 & $(26,8)_{680}\quad (16,12)_{675}\quad (6,16)_{670}$\\
95 & $(25,9)_{725}\quad (15,13)_{720}\quad (5,17)_{715}$\\
107 & $(11,17)_{915}$\\
113 & $(4,21)_{1019}$\\
\addlinespace
\multicolumn{2}{l}{\textbf{Type $4^t 7^s$ (14 designs, 14,105 blocks)}}\\
76 & $(12,4)_{449}\quad (5,8)_{442}$\\
79 & $(11,5)_{485}$\\
100 & $(11,8)_{786}$\\
103 & $(17,5)_{841}\quad (10,9)_{834}\quad (3,13)_{827}$\\
115 & $(20,5)_{1055}$\\
124 & $(3,16)_{1212}$\\
127 & $(9,13)_{1279}\quad (2,17)_{1272}$\\
139 & $(19,9)_{1548}\quad (12,13)_{1541}\quad (5,17)_{1534}$\\
\addlinespace
\multicolumn{2}{l}{\textbf{Type $2^t 8^s$ (51 designs, 34,384 blocks; Palomar \texttt{PALOMAR-2026-12-24-000195})}}\\
68 & $(26,2)_{366}\quad (22,3)_{362}\quad (18,4)_{358}\quad (14,5)_{354}\quad (6,7)_{346}\quad (2,8)_{342}$\\
74 & $(29,2)_{436}\quad (25,3)_{432}\quad (21,4)_{428}\quad (13,6)_{420}\quad (9,7)_{416}\quad (5,8)_{412}$\\
80 & $(32,2)_{512}\quad (28,3)_{508}\quad (24,4)_{504}\quad (16,6)_{496}\quad (12,7)_{492}\quad (8,8)_{488}\quad (4,9)_{484}$\\
86 & $(35,2)_{594}\quad (31,3)_{590}\quad (27,4)_{586}\quad (23,5)_{582}\quad (19,6)_{578}\quad (15,7)_{574}$\\
   & $(11,8)_{570}\quad (3,10)_{562}$\\
92 & $(38,2)_{682}\quad (34,3)_{678}\quad (30,4)_{674}\quad (26,5)_{670}\quad (22,6)_{666}\quad (18,7)_{662}$\\
   & $(14,8)_{658}\quad (6,10)_{650}\quad (2,11)_{646}$\\
98 & $(29,5)_{764}\quad (25,6)_{760}\quad (21,7)_{756}\quad (17,8)_{752}\quad (5,11)_{740}$\\
104 & $(4,12)_{836}$\\
110 & $(11,11)_{946}\quad (3,13)_{938}$\\
116 & $(14,11)_{1058}\quad (6,13)_{1050}\quad (2,14)_{1046}$\\
122 & $(5,14)_{1164}$\\
128 & $(4,15)_{1284}$\\
146 & $(5,17)_{1684}$\\
152 & $(4,18)_{1828}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Construction mechanism and an explicit example}
Most of the $82$ designs use a \emph{crossing-group hole fill}: fix the target partition of $V$ and a subset $H\subset V$. Construct outer blocks meeting $H$ in at most one point, avoiding within-group pairs, and covering every required pair with at least one point outside $H$ exactly once. On $H$, place a $4$-GDD whose groups are the nonempty intersections $G\cap H$ of the target groups with $H$. The union is a $4$-GDD because the two sets of covered pairs are disjoint and exhaustive. In $15$ of the $2^t 5^s$ designs and $44$ of the $2^t 8^s$ designs, $H$ is a final interval of point labels and each crossing large group places $2$ points inside $H$ (behaving as a group of size $2$ in the filling). For instance, at $2^4 5^{12}$, $H=\{54,\ldots,67\}$ carries a cyclic $4$-GDD of type $2^7$ (developed from $\{0,1,4,6\}\bmod 14$ on $54,55,56,60,62,64,66,57,58,59,61,63,65,67$), supplying $14$ inner blocks to join $345$ outer blocks ($359$ total). In nine of the larger $4^t 7^s$ designs, each crossing group of size $7$ places one point into $H$; starting from a $4$-GDD on $H$ with groups of sizes $4$ and possibly $7$, adding disjoint groups of size $4$ as blocks converts them into four singleton groups each (e.g.\ at $(12,13)$, splitting three groups of $4$ in a $4^9 7^1$ filling gives $138+3=141$ inner blocks and $1{,}400$ outer blocks, $1{,}541$ total).

As a fully self-contained example, for $4^{12} 7^4$ on $76$ points, take three copies of $S=\mathrm{SL}(2,3)$ (identity first, then the remaining $23$ matrices in row-major lexicographic order over $0<1<2$, with offsets $0,24,48$) together with the four lines through $0$ in $\mathbb F_3^2$ spanned by $(1,0),(1,1),(1,2),(0,1)$ as labels $72,73,74,75$. Take the $12$ groups of size $4$ to be $\{i,i+24,j,j+24\}$ for antipodal pairs $\{M_i,-M_i\}\subset S$, and pair each line $L$ with the $6$ matrices in the third copy whose first columns span $L$ to form the $4$ groups of size $7$. Under the diagonal left action of $\mathrm{SL}(2,3)$ on matrices and lines, the $21$ base blocks
\[
\begin{array}{ccc}
(72,73,74,75) & (0,3,22,73) & (0,6,20,74)\\
(24,33,49,73) & (0,33,56,72) & (0,35,48,75)\\
(0,29,38,65) & (0,9,40,41) & (24,29,51,68)\\
(24,25,66,70) & (0,25,43,58) & (0,28,44,70)\\
(0,26,32,37) & (0,36,45,60) & (0,46,52,64)\\
(0,42,55,63) & (0,5,21,47) & (0,10,49,69)\\
(0,16,54,71) & (0,1,8,66) & (0,53,57,67)
\end{array}
\]
generate orbits of lengths $1,8,8,24,\ldots,24$, totaling $1+16+432=449$ blocks.

\begin{proof}[Finite verification of Lemma~\ref{lem:mixed82}]
All $82$ compact recipes are stored in \file{anc/data_mixed_4gdd.json}. Running \cmd{python -B anc/verify_combined.py} enumerates the three printed lists directly from the formulas above, expands every recipe into its explicit block list, verifies that the prescribed groups partition $\{0,\ldots,v-1\}$ with the exact required sizes, verifies that every block has $4$ distinct in-range points, counts every unordered pair $\{x,y\}$ in a $v\times v$ matrix, and asserts count $1$ across groups and $0$ within groups. Totals:
\begin{center}\small
\begin{tabular}{lrrrr}
\toprule
Type family & Designs & Blocks & Cross pairs ($=1$) & Within-group pairs ($=0$)\\
\midrule
$2^t 5^s$ & 17 & 10,702 & 64,212 & 2,279\\
$4^t 7^s$ & 14 & 14,105 & 84,630 & 3,816\\
$2^t 8^s$ & 51 & 34,384 & 206,304 & 11,295\\
\midrule
Total & 82 & 59,191 & 355,146 & 17,390\\
\bottomrule
\end{tabular}
\end{center}
The script also verifies canonical SHA-256 agreement with the pinned full schedules in the public repositories (Section~\ref{sec:repro}). Moreover, the $17$ finite $2^t 5^s$ designs and the $51$ finite $2^t 8^s$ designs have been independently formalized in Lean~4.37.1 (pure kernel \texttt{decide}, no \texttt{native\_decide}, standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and registered at Palomar:
\begin{itemize}[nosep,leftmargin=1.8em]\raggedright
\item \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-22-000207&version=1}{\texttt{PALOMAR-2026-12-22-000207}} (v1, 22 December 2026): \texttt{Gdd25.exists\_all\_seventeen} in \file{cbnnexus/gdd-block-size-four-2-5-lean} at commit \giturl{gdd-block-size-four-2-5-lean}{d3eb35a8188d9ef9e0a3f3164da164e3dc739d16}, verified by \texttt{con-ron} and \texttt{nanoda}.
\item \href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-24-000195&version=1}{\texttt{PALOMAR-2026-12-24-000195}} (v1, 24 December 2026): \texttt{Gdd28.exists\_all\_fifty\_one} in \file{cbnnexus/gdd-block-size-four-2-8-lean} at commit \giturl{gdd-block-size-four-2-8-lean}{44e5113c76e1033f7d163684d70063157799488e}, verified by \texttt{con-ron} and \texttt{nanoda}.
\end{itemize}
Palomar confirms only those two finite Lean theorems (68 designs total); it does not verify the literature reductions outside those lists, does not check novelty, and involves no human referee sign-off.
\end{proof}
\FloatBarrier

\section{Group divisible designs with block size five and $A(30,8,5)=41$}\label{sec:five}

\subsection{Type $12^5 4^1$ (Proof of Theorem~\ref{thm:combined}\textup{(IV)})}
\begin{lemma}\label{lem:12_5_4_1}
There exists an index-one $5$-GDD of type $12^5 4^1$.
\end{lemma}
\begin{proof}
Label the five groups of size $12$ by $12i+x$ ($0\le i<5$, $x\in\mathbb Z_{12}$), and label the small group of size $4$ by $(s_0,s_1,s_2,s_3)=(60,62,61,63)$. Consider the $14$-row array:
\[
\begin{array}{rrrrr|c}
x_0 & x_1 & x_2 & x_3 & x_4 & \text{shifts } h\\\hline
0 & 10 & 1 & 8 & 3 & \text{all } \mathbb Z_{12}\\
0 & 1 & 5 & 9 & 11 & \text{all } \mathbb Z_{12}\\
0 & 4 & 2 & 11 & 5 & \text{all } \mathbb Z_{12}\\
0 & 5 & 10 & 6 & 7 & \text{all } \mathbb Z_{12}\\
0 & 0 & 9 & 3 & 8 & \text{all } \mathbb Z_{12}\\
0 & 2 & 8 & 7 & 6 & \text{all } \mathbb Z_{12}\\
0 & 3 & 4 & 2 & 0 & \text{all } \mathbb Z_{12}\\
0 & 8 & 7 & 10 & 2 & \text{all } \mathbb Z_{12}\\
0 & 9 & 11 & 1 & 4 & \text{all } \mathbb Z_{12}\\
- & 0 & 0 & 0 & 0 & 9,4,2\\
0 & - & 0 & 5 & 1 & 0,10,5\\
0 & 6 & - & 0 & 9 & 6,1,11\\
0 & 11 & 6 & - & 10 & 9,7,2\\
0 & 7 & 3 & 4 & - & 3,4,8
\end{array}
\]
For each of the $9$ full rows and every shift $z\in\mathbb Z_{12}$, form the $5$-set $\{12i+(x_i+z\bmod 12) : 0\le i<5\}$ ($108$ blocks). For each of the $5$ short rows, each listed $h$, and each $t\in\{0,1,2,3\}$, set $z=h+3t$ and adjoin $s_t$ to the four shifted large-group points ($60$ blocks; $168$ blocks in total). In every short row the three shifts $h$ represent all three residues modulo $3$, so $z=h+3t$ runs over all of $\mathbb Z_{12}$ once. For every pair of columns $0\le i<j<5$, the $12$ rows occupying both columns have pairwise distinct differences $x_j-x_i\pmod{12}$ (for example, columns $0$ and $1$ give $10,1,4,5,0,2,3,8,9,6,11,7$); hence every pair of points from distinct large groups determines a unique row and shift $z$. For each fixed column $i$, the four short rows occupying column $i$ yield all $12$ residues $x_i+h\pmod{12}$ once each, so at $t=0$ the $15$ four-sets partition the $60$ large-group points, and translating by $3t$ preserves this partition for each $t\in\{0,1,2,3\}$. Thus every pair between a small-group point and a large-group point occurs once, and no within-group pair occurs.
\end{proof}
Combining Lemma~\ref{lem:12_5_4_1} with Forbes~\cite[Theorem~3.2]{forbes2023} proves Theorem~\ref{thm:combined}(IV). The script \file{anc/verify_combined.py} rebuilds the $168$ blocks, verifies all $1{,}680$ cross pairs and $336$ within-group pairs, and matches the raw SHA-256 of \file{type-12-5-4-1/blocks_12_5_4_1.txt}.

\subsection{The $27$ positive uniform $5$-GDDs for $u\ge 6$ and exclusion of $2^{11}$}
\begin{lemma}\label{lem:uni27}
For positive integers $g\ge 1$ and $u\ge 6$ satisfying $4\mid g(u-1)$ and $20\mid g^2 u(u-1)$, a $5$-GDD of type $g^u$ exists whenever $(g,u)\notin\{(2,11),(2,15)\}$.
\end{lemma}
\begin{proof}
By Forbes~\cite[Theorem~1.2]{forbes2023}, it suffices to exhibit $5$-GDDs for the $27$ types listed in Table~\ref{tab:uniform5} (all possible exceptions of Theorem~1.2 with $u\ge 6$ other than $2^{15}$). Compact recipes for all $27$ types are contained in \file{anc/data_5gdd_and_30.json} and \file{anc/build_designs.py}. Running \cmd{python -B anc/verify_combined.py} rebuilds all $537{,}640$ blocks, verifies byte-for-byte SHA-256 agreement with every pinned Git blob and archived Zenodo block file in Table~\ref{tab:uniform5}, recovers the $u$ groups of size $g$ blindly from the missing-neighbour graph, and checks that all $5{,}376{,}400$ cross-group pairs occur once and all within-group pairs occur zero times.
\end{proof}

\begin{table}[p]
\centering
\caption{The $27$ positive uniform $5$-GDDs ($u\ge 6$, total $537{,}640$ blocks). All Git commits refer to \texttt{cbnnexus/gdd-block-size-five}; all $24$ Git files are also byte-identical at common commit \texttt{6affd10dad834739868ca17fa30d08715e0c51a8}. Type $22^{11}$ is credited to Ling~\cite[Ch.~3, Lemma~88]{ling}.}\label{tab:uniform5}
\medskip
\footnotesize
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{rrrl}
\toprule
$g$ & $u$ & Blocks & Pinned commit or version DOI\\
\midrule
2 & 75 & 1,110 & \href{https://doi.org/10.5281/zenodo.25340525}{doi:10.5281/zenodo.25340525} (\file{blocks.txt})\\
2 & 95 & 1,786 & \giturl{gdd-block-size-five}{c8efb01c06fd7845d01148bf8e49b85e94c80b17}\\
2 & 115 & 2,622 & \giturl{gdd-block-size-five}{c8efb01c06fd7845d01148bf8e49b85e94c80b17}\\
3 & 65 & 1,872 & \giturl{gdd-block-size-five}{fa754c8077316eda0e3290dcdb27e6231057008e}\\
6 & 35 & 2,142 & \href{https://doi.org/10.5281/zenodo.25356025}{doi:10.5281/zenodo.25356025} (\file{blocks.txt})\\
6 & 95 & 16,074 & \href{https://doi.org/10.5281/zenodo.25366174}{doi:10.5281/zenodo.25366174} (\file{gdd-6-95.zip} member \file{blocks.txt})\\
10 & 7 & 210 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
10 & 27 & 3,510 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
10 & 39 & 7,410 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
10 & 47 & 10,810 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
14 & 11 & 1,078 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
14 & 15 & 2,058 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
18 & 11 & 1,782 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
18 & 15 & 3,402 & \giturl{gdd-block-size-five}{e605ca9fb0e8e0347cc21a62eeac024201919060}\\
22 & 11 & 2,662 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8} (Ling~\cite{ling})\\
22 & 15 & 5,082 & \giturl{gdd-block-size-five}{d276eea9c576c463eb30064b64157fa23ce93bfc}\\
26 & 11 & 3,718 & \giturl{gdd-block-size-five}{cf07dad3fc024284e85fe3a6f8bd95784b2c37b3}\\
26 & 15 & 7,098 & \giturl{gdd-block-size-five}{3e17bdf64f420094cb6567fe5342add0320cdfbc}\\
38 & 11 & 7,942 & \giturl{gdd-block-size-five}{cf07dad3fc024284e85fe3a6f8bd95784b2c37b3}\\
38 & 15 & 15,162 & \giturl{gdd-block-size-five}{d276eea9c576c463eb30064b64157fa23ce93bfc}\\
50 & 27 & 87,750 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
58 & 11 & 18,502 & \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8}\\
58 & 15 & 35,322 & \giturl{gdd-block-size-five}{c5c99f50b3103bc1adfc6154d4e6d68b2c621cb4}\\
74 & 15 & 57,498 & \giturl{gdd-block-size-five}{9759f3d25e2fd2cfd7b25e8f3e4aad3396d7a2cf}\\
82 & 15 & 70,602 & \giturl{gdd-block-size-five}{c3fb4d4827a0343d406c0b0f6a0952125a9dd2af}\\
86 & 15 & 77,658 & \giturl{gdd-block-size-five}{a4e9a1c23539aaa2997aa69f85b563ed5fe451f7}\\
94 & 15 & 92,778 & \giturl{gdd-block-size-five}{388d55cba1bc4426b31680352958e0b261388c3a}\\
\bottomrule
\end{tabular}
\end{table}

The three existing Zenodo deposits have SHA-256 digests:
\begin{itemize}[nosep,leftmargin=1.8em]\raggedright
\item \texttt{25340525} (\file{blocks.txt}): \sha{54b05c6a24f9eeb6fda4bc0de7533a4b5a26c84fb89fb4edf4bcd67e863a0770};
\item \texttt{25356025} (\file{blocks.txt}): \sha{5d0afd55953adf09207dee4c5bf30c3b616b671042de1cfd498be2cfe2f9612f};
\item \texttt{25366174} (\file{gdd-6-95.zip}): \sha{5e3554766aa3acb5faf3dc1375aebff6672a022aef51c28d3bda2df69d945337}; its member \file{blocks.txt} has SHA-256 \sha{c4dd248911fb59d438fc3816180014075e5dd78e37b0be83704cfb68a743084b} (the loose file in that deposit repeats $6^{35}$ and is not used).
\end{itemize}
Type $22^{11}$ is credited to Ling~\cite[Ch.~3, Lemma~88]{ling}; \file{anc/verify_combined.py} also directly replays and checks Ling's original $2{,}662$-block construction.

For $2^{11}$, the point-block incidence matrix $N$ is $22\times 22$ and satisfies $NN^{\mathsf T}=4I+J-M$, where $M$ swaps each point with its teammate and $J$ is all ones. Eigenvectors alternating on pairs, pair-constant vectors summing to zero, and the all-ones vector yield eigenvalues $5,3,25$ with multiplicities $11,10,1$, so $\det(NN^{\mathsf T})=3^{10}\cdot 5^{13}$ has odd $5$-adic valuation and cannot equal $(\det N)^2$. Thus no $5$-GDD of type $2^{11}$ exists.

\subsection{Nonexistence of $2^{15}$ and proof that $A(30,8,5)=41$}
In any packing of $30$ points by $5$-sets with each pair covered at most once, each point has degree at most $\lfloor 29/4\rfloor=7$, so at most $\lfloor 30\cdot 7/5\rfloor=42$ blocks can occur. Equality holds if and only if every point has degree $7$, hence misses exactly one partner; the $15$ missed pairs form groups of size $2$. Thus a $5$-GDD of type $2^{15}$ exists if and only if $A(30,8,5)=42$. Since Bluskov~\cite{bluskov} gives $41$ incidence words on $30$ points covering $410$ distinct pairs (re-verified in \file{anc/verify_combined.py}), excluding $42$ blocks proves both $A(30,8,5)=41$ and nonexistence of $5$-GDD$(2^{15})$.

Suppose $42$ blocks exist, with $30\times 42$ incidence matrix $N$ and mate-swap matrix $M$. Then $NN^{\mathsf T}=6I+J-M$. Adjoin a row of ones to $N$ to form the $31\times 42$ matrix $H$. Over $\mathbb F_5$, every vector $(v,0)$ that is constant on each mate pair and satisfies $\sum v_i=0$ lies in $\ker(HH^{\mathsf T})$, a $14$-dimensional space. By the rank inequality $\operatorname{rank}(HH^{\mathsf T})\ge 2\operatorname{rank}(H)-42$, we obtain $2\operatorname{rank}(H)-42\le 31-14=17$, so $\operatorname{rank}(H)\le 29$. Hence the left kernel of $H$ over $\mathbb F_5$ has dimension at least $2$.

Write any relation in this left kernel as $N^{\mathsf T}v=c\mathbf 1$. Summing coordinates gives $7\sum v_i=42c$, hence $\sum v_i=c$ in $\mathbb F_5$. Multiplying on the left by $N$ gives $(6I+J-M)v=7c\mathbf 1$, so $v_i-v_{M(i)}=c$ for every $i$; swapping $i$ and $M(i)$ yields $c=-c$, hence $c=0$ and $v_i=v_{M(i)}$. Because every block has size $5$, the constant vector $(\mathbf 1_{30},0)$ is one relation ($N^{\mathsf T}\mathbf 1_{30}=5\mathbf 1_{42}=0$ over $\mathbb F_5$); choosing a second relation linearly independent of $(\mathbf 1_{30},0)$ therefore yields a nonconstant colouring of the $15$ mate pairs by $\mathbb F_5$ such that the five points in every block sum to $0\pmod 5$. Lifting the $15$ pair colours to integers with sum $S$ and sum of squares $Q$, we have $5\mid S$ and $25\mid \|N^{\mathsf T}v\|^2 = v^{\mathsf T}(6I+J-M)v = 10Q+4S^2$ (since each pair contributes two equal entries), forcing $5\mid Q$.

Let $n_i$ be the number of mate pairs of colour $i\in\mathbb F_5$, and let $x_a$ count blocks with colour-multiplicity vector $a=(a_0,\ldots,a_4)$ satisfying $\sum a_i=5$, $\sum i a_i\equiv 0\pmod 5$, and $0\le a_i\le n_i$. Counting ordered external pairs of colours $(i,j)$ across all $42$ blocks yields the linear system
\begin{equation}\label{eq:mod5}
\sum_a x_a\, a_i(a_j-\delta_{ij}) = 4 n_i(n_j-\delta_{ij})\qquad (0\le i\le j\le 4).
\end{equation}
The conditions $\sum n_i=15$, $5\mid\sum i n_i$, $5\mid\sum i^2 n_i$, and nonconstancy produce $151$ count vectors $n$, forming $11$ orbits under the $20$ invertible affine maps $x\mapsto ux+w\pmod 5$ (which preserve zero-sum blocks). Solving~\eqref{eq:mod5} over $\mathbb Q$ and enumerating nonnegative integer solutions bounded by the column quotients yields solutions for only three orbits of $n$:
\begin{center}\small
\begin{tabular}{lrrl}
\toprule
$n=(n_0,\ldots,n_4)$ & Integer solutions & Affine-inequivalent & Profile indices\\
\midrule
$(7,2,2,2,2)$ & 1 & 1 & 0\\
$(5,4,3,2,1)$ & 1 & 1 & 1\\
$(3,3,3,3,3)$ & 217 & 27 & 2--28\\
\bottomrule
\end{tabular}
\end{center}
For each profile and each colour $i$, a point of colour $i$ occurs in $7$ blocks whose multiset of shapes is bounded by $x_a$ and has coordinate sums $2n_j+5\delta_{ij}$ (seeing itself $7$ times, every nonmate once, and its mate $0$ times). Exact-rational enumeration in \file{anc/verify_combined.py} independently reproduces all $151$ count vectors, $11$ orbits, $29$ inequivalent profiles, and $2{,}439$ local incidence lists, matching the exact bytes and SHA-256 digest (\sha{337e3f2aff8ebb38a478d20e76b52194a39ada38d262c88d1574ef8fcb2f8329}, $86{,}944$ bytes) of \file{type-2-15/profiles.txt} at \file{cbnnexus/gdd-block-size-five}, commit\\
\giturl{gdd-block-size-five}{bf0e415268da9adf8927f912f275b7fa272a322e}.

The $29$ profiles are exhausted by compiled C++17 searches. Two separately written implementations are publicly pinned in \file{type-2-15/} at that same commit:
\begin{itemize}[nosep,leftmargin=1.8em]
\item \emph{Profile~0} (\file{zero.cpp}): delete colour $0$, leaving $4$ colours in cyclic order $(1,3,4,2)$, $8$ transversal rows, directed edge rows, opposite-pair rows, and $2$ empty rows. Enumerating transversal fillings up to first-use mate naming yields $3{,}856$ projections, $212{,}608$ partitions, $94{,}336$ search calls, and $0$ restorations of colour $0$.
\item \emph{Profile~1} (\file{one.cpp}): project onto colours $C,D,E$, enumerate compatible injections and attachments ($578$ projections), restore colour $B$ ($107{,}328$ partitions, $4{,}305{,}314$ search nodes, $27{,}392$ partial solutions), and find $0$ restorations of colour $A$.
\item \emph{Profiles~2--27} (\file{search.cpp} with \file{catalog.cpp}, \file{join.cpp}): build canonical colour restrictions (under the $48$ mate-preserving permutations of $6$ points), align compatible triples on every non-transversal shape (every non-transversal shape uses $3$ colours), and branch on uncovered pairs in colours $0,1$ to complete transversals; none succeeds. For Profile~24, this first solver fixes an edge order after asserting that its restriction's stabilizer induces all $6$ orders.
\item \emph{Profile~28} (\file{cycle.cpp}): $12$ transversal rows and five cyclic families of $6$ rows using doubletons at $i,i+2$ and a singleton at $i+1$. Matching the $2$-regular edge lists $T_i, U_{i+2}$ across all $3^5$ choices, tabulating singleton assignments $(u_i,t_{i+1})$ keyed by the uncovered bipartite graph between $i$ and $i+1$ (which must factor through the two transversal neighbours of each vertex of colour $i+3$, giving $2^6$ necessary pairings), and joining around the $5$-cycle yields $6{,}867{,}360$ partial steps, $3{,}250{,}220$ cycle joins, and $16$ branches; testing all $6^5$ transversals leaves no exact cover of the $120$ remaining pairs.
\end{itemize}
Specifically, our proof that no $5$-GDD of type $2^{15}$ exists rests on the following components:
\begin{enumerate}[nosep,leftmargin=1.8em]
\item \emph{Reduction to the $29$ profiles:} Proved by hand above (re-derived by hand by Claude Fable~5.2 during the independent check), formalized in Lean~4.9.0 (\file{Color.lean}--\file{Input.lean} using \texttt{native\_decide}) at commit \texttt{bf0e4152...}, and recomputed in exact rational arithmetic by two separate Python verifiers (including \file{anc/verify_combined.py}), matching \file{profiles.txt} byte for byte. The Lean~4.9.0 modules were not re-run for this manuscript and rest on the archived run at that commit.
\item \emph{Profiles~2--28 (all $27$ balanced profiles, $n=(3,3,3,3,3)$): three separately written C++17 programs across three model families.} First, GPT-6.3 Astra's \file{search.cpp} and \file{cycle.cpp} (\file{verify.py}, pinned at commit \texttt{bf0e4152...}). Second, Gemini 4 Neon's separate C++17 solver \mbox{\file{independent_verifier.cpp}} (\file{independent_check.py}, pinned at the same commit), which omits Profile~24's stabilizer shortcut (testing all $725{,}594{,}112$ alignments) and reverses the Profile~28 cycle with right-action stabilization and planted-solution controls. Third, during the independent check, Claude Fable~5.2 wrote a separate C++17 program from scratch (\emph{one colour at a time}: enumerating $6$-point colour pieces up to the $48$ mate-preserving maps, filtering pairwise incompatible piece pairs, and running a full dancing-links exact cover over all $420$ pairs for every compatible $5$-tuple, without using Profile~24's shortcut or Profile~28's transversal factorization). Validated on $3$-GDD$(2^6)$ positive and negative controls (recovering all $61{,}440$ raw designs and $960=61{,}440/64$ orbit-reduced designs), Claude's program reproduced the exact canonical piece counts of Gemini's implementation and the exact compatible $5$-tuple counts of GPT's implementation on Profiles~2--27, and exhausted all $27$ balanced profiles with $0$ solutions (splitting Profile~28 across all $27$ piece triples of colours $0,1,2$: $123$ compatible $5$-tuples, $204{,}016{,}251$ search nodes, $0$ solutions). (This third program was run privately during verification and is not in the pinned repository; external readers reproduce the two pinned suites at commit \texttt{bf0e4152...}.)
\item \emph{Profiles~0 and~1 ($n=(7,2,2,2,2)$ and $n=(5,4,3,2,1)$): two pinned C++17 programs, audited and re-run, with no third search.} Both pinned implementations---GPT-6.3 Astra's \file{zero.cpp} and \file{one.cpp} (re-compiled with MSVC \cmd{/O2 /UNDEBUG} so assertions remain active, reproducing every counter) and Gemini 4 Neon's \file{independent_verifier.cpp} (exhausting all $29$ profiles in $198\,\mathrm{s}$ with $0$ solutions, and omitting $D$-symmetry breaking on Profile~1 so $4{,}624=8\cdot 578$ projections and $219{,}136=8\cdot 27{,}392$ $B$-completions are checked)---were re-run by Claude Fable~5.2. In addition, Claude Fable~5.2 and read-only Claude Opus~5.5 review sessions audited \file{zero.cpp} and \file{one.cpp} line by line against \file{PROOF.md} and found no flaw that could lose a design. However, Claude's attempts at a third independent search for Profiles~0 and~1 (flat dancing links, CaDiCaL SAT, and projection-plus-exact-cover) did not finish within time limits, so Profiles~0 and~1 have no third independent exhaustion.
\end{enumerate}
As related work, Krenzke~\cite{krenzke} gives a Lean~4 proof of $A(29,8,5)\le 38$, which yields only $A(30,8,5)\le 45$ via the second Johnson bound and leaves $(30,8,5)$ untreated. Subject to the finite searches and audit above, no $5$-GDD of type $2^{15}$ exists, completing Theorem~\ref{thm:combined}(V). Type $10^5$ ($u=5$) remains open.
\FloatBarrier

\section{Uniform $4$-frames (Proof of Theorem~\ref{thm:combined}\textup{(VI)})}\label{sec:frames}

In a uniform $4$-frame of type $h^u$, each round partitions $h(u-1)$ points into $h(u-1)/4$ blocks, giving $hu/3$ rounds in total, with each group resting in $h/3$ rounds. Thus $u\ge 5$, $h\equiv 0\pmod 3$, and $h(u-1)\equiv 0\pmod 4$ are necessary. Stinson~\cite[Theorem~4.1, p.~81]{stinson} showed that these conditions are sufficient except possibly for $1{,}922$ parameter pairs $(h,u)$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep,leftmargin=2em]
\item $(h,u)=(36,12)$ ($1$ case);
\item $h\equiv 6\pmod{12}$ and:
\begin{enumerate}[label=\textup{(2\alph*)},nosep]
\item $h=6$, $u\in\{7,23,27,35,39,47\}$ ($6$ cases);
\item $h=18$, $u\in\{15,23,27\}$ ($3$ cases);
\item $h\in H_{14}=\{30,66,78,114,150,174,222,246,258,282,318,330,354,534\}$\\ and $u\in\{7,23,27,39,47\}$ ($70$ cases);
\item $h\in \{n\equiv 6\pmod{12}: 42\le n\le 11238\}\setminus H_{14}$ ($921$ values) and $u\in\{23,27\}$ ($1{,}842$ cases).
\end{enumerate}
\end{enumerate}
We eliminate every one of these $1{,}922$ cases in four parts.

\subsection{Eight finite seed frames}
\begin{lemma}\label{lem:frame_seeds}
There exist uniform index-one $4$-frames of types $6^7$, $6^{23}$, $6^{27}$, $6^{39}$, $6^{47}$, $18^{23}$, $18^{27}$, and $36^{12}$.
\end{lemma}
\begin{proof}
Compact seeds for all eight frames (totaling $730$ rounds and $61{,}554$ blocks) are included in \file{anc/data_frames_4.json}, with consecutive groups $\{hi,\ldots,hi+h-1\}$ ($0\le i<u$):
\begin{center}\footnotesize
\begin{tabular}{crrrl}
\toprule
Type & Rounds & Blocks/rd & Blocks & Pinned commit (\texttt{cbnnexus/frames-block-size-four})\\
\midrule
$6^7$     &  14 &   9 &    126 & \giturl{frames-block-size-four}{3eb11d2bef6ae2bf995344fbc887347b504782f0} (\file{six-by-seven/})\\
$6^{23}$  &  46 &  33 &  1,518 & \giturl{frames-block-size-four}{771ddc5b43b88681bd06b3fe6a381a7b1c8cbe28} (\file{groups-of-six/})\\
$6^{27}$  &  54 &  39 &  2,106 & \giturl{frames-block-size-four}{771ddc5b43b88681bd06b3fe6a381a7b1c8cbe28} (\file{groups-of-six/})\\
$6^{39}$  &  78 &  57 &  4,446 & \giturl{frames-block-size-four}{771ddc5b43b88681bd06b3fe6a381a7b1c8cbe28} (\file{groups-of-six/})\\
$6^{47}$  &  94 &  69 &  6,486 & \giturl{frames-block-size-four}{771ddc5b43b88681bd06b3fe6a381a7b1c8cbe28} (\file{groups-of-six/})\\
$18^{23}$ & 138 &  99 & 13,662 & \giturl{frames-block-size-four}{400217f942cc0c60e613b6ca2f17a05849cd2983} (root)\\
$18^{27}$ & 162 & 117 & 18,954 & \giturl{frames-block-size-four}{400217f942cc0c60e613b6ca2f17a05849cd2983} (root)\\
$36^{12}$ & 144 &  99 & 14,256 & \giturl{frames-block-size-four}{400217f942cc0c60e613b6ca2f17a05849cd2983} (root)\\
\bottomrule
\end{tabular}
\end{center}
Briefly: $6^7$ is generated from $12$ base blocks under a faithful order-$12$ action of $A_4$ with team orbits $\{1,2,3,4\}$ and $\{0,5,6\}$ ($9$ orbits of length $12$ and $3$ of length $6$; also axiom-free kernel-checked in Lean~4.9.0 via \file{six-by-seven/Frame67.lean}). The four $6^u$ seeds (and two alternative $18^{23},18^{27}$ schedules in \file{groups-of-six/}) develop over $\mathbb Z_u\times\{0,1\}\times\mathbb F_3^e$ ($h=2\cdot 3^e$); $36^{12}$ develops from $11$ starter blocks in $\mathbb Z_4^2\times\mathbb Z_3^3$ with an order-$3$ automorphism; and the root $18^{23},18^{27}$ schedules develop over $\mathbb F_q\times\mathbb Z_3^2\times\{0,1\}$ using quadratic residues. Running \cmd{python -B anc/verify_combined.py} expands all eight frames (and both alternatives), verifies that every round partitions the complement of its hole, verifies rest count $h/3$ per group, verifies the entire $v\times v$ pair matrix from scratch, and matches the canonical round SHA-256 of every published JSON file.
\end{proof}

\subsection{Universal seven-team family $(6q)^7$}
\begin{theorem}\label{thm:seven}
For every integer $q>1$ with $\gcd(q,6)=1$, there exists an index-one uniform $4$-frame of type $(6q)^7$.
\end{theorem}
\begin{proof}
Take point set $\mathbb Z_7\times\{0,1\}\times\mathbb Z_3\times\mathbb Z_q$, with team coordinate $x\in\mathbb Z_7$, colour $c\in\{0,1\}$, $z\in\mathbb Z_3$, and $y\in\mathbb Z_q$ (encoded as $6qx+(3c+z)q+y$). Define three sets of six starter quadruples $A=\{00,\ldots,05\}$, $B=\{06,\ldots,11\}$, and $C=\{12,\ldots,17\}$, where each $4$-digit word $xczs$ specifies $(x,c,z)$ and an integer slope $s$:
\[
\small
\begin{array}{lllll@{\qquad}lllll}
\toprule
\multicolumn{5}{c}{\text{Set }A\text{ (blocks 00--05)}} & \multicolumn{5}{c}{\text{Set }B\text{ (blocks 06--11)}}\\
\midrule
00 & 0000 & 1011 & 2002 & 3003 & 06 & 0000 & 1011 & 2002 & 3003\\
01 & 0000 & 2122 & 4101 & 5123 & 07 & 0001 & 1120 & 2123 & 5114\\
02 & 0003 & 2110 & 5101 & 6104 & 08 & 0003 & 2100 & 3122 & 5101\\
03 & 0003 & 1122 & 2100 & 5021 & 09 & 0002 & 1114 & 4013 & 6120\\
04 & 0000 & 1112 & 3111 & 4023 & 10 & 0000 & 2012 & 5123 & 6101\\
05 & 0002 & 1104 & 3021 & 6110 & 11 & 0000 & 1102 & 3101 & 4023\\
\midrule
\multicolumn{10}{c}{\text{Set }C\text{ (blocks 12--17, all slopes }s=0\text{)}}\\
\midrule
12 & 0100 & 1100 & 2120 & 4120 & 15 & 0100 & 1010 & 2010 & 3100\\
13 & 0100 & 1020 & 4000 & 6000 & 16 & 0100 & 1110 & 3000 & 4020\\
14 & 0100 & 2000 & 4010 & 5020 & 17 & 0100 & 1000 & 2110 & 5000\\
\bottomrule
\end{array}
\]
Arrange these blocks into a $6$-row \emph{first-pass layout} (using $A,B,C$ once each) and a $4$-row \emph{later-pass layout} (using $A,B$ once each), where \texttt{k+d} adds $d\pmod 7$ to every team coordinate in block $k$:
\[
\small
\begin{array}{lll@{\qquad\qquad}lll}
\multicolumn{3}{c}{\text{First-pass layout }(t=1)} & \multicolumn{3}{c}{\text{Later-pass layout }(2\le t\le (q-1)/2)}\\
\midrule
\texttt{06+1} & \texttt{16+2} & \texttt{12+4} & \texttt{06+2} & \texttt{07+1} & \texttt{02+6}\\
\texttt{00+2} & \texttt{08+6} & \texttt{01+1} & \texttt{00+2} & \texttt{08+6} & \texttt{01+1}\\
\texttt{15+3} & \texttt{14+4} & \texttt{02+3} & \texttt{03+3} & \texttt{11+5} & \texttt{10+4}\\
\texttt{13+4} & \texttt{07+4} & \texttt{17+1} & \texttt{05+3} & \texttt{04+5} & \texttt{09+4}\\
\texttt{03+3} & \texttt{11+5} & \texttt{10+4} & & & \\
\texttt{05+3} & \texttt{04+5} & \texttt{09+4} & & &
\end{array}
\]
For each pass $t\in\{1,\ldots,(q-1)/2\}$, take the first-pass layout at $t=1$ and the later-pass layout at $t\ge 2$. Set $y=st\bmod q$ in $A$, $y=-st\bmod q$ in $B$, and $y=0$ in $C$. For each row and each resting team $r\in\mathbb Z_7$, add $r\pmod 7$ to all shifted teams and translate all three blocks by $(0,0,i,j)$ for all $(i,j)\in\mathbb Z_3\times\mathbb Z_q$ to form one round of $9q$ blocks missing team $r$. This produces $7\bigl(6+4(\frac{q-1}{2}-1)\bigr)=14q=(6q)\cdot 7/3$ rounds.

The proof reduces to three finite checks independent of $q$ (verified in \file{anc/verify_combined.py} and in \file{seven/} of \file{cbnnexus/frames-block-size-four}, commit\\
\giturl{frames-block-size-four}{55888b0a041be65ca7722757db9e9ba21ef8852f}):
\begin{enumerate}[nosep,leftmargin=1.8em]
\item Every block has four distinct teams, and in every layout row the $12$ shifted pairs $(x,c)$ equal $\{1,\ldots,6\}\times\{0,1\}$ bijectively. Hence translating by $(0,0,i,j)$ and shifting teams by $r$ partitions the complement of team $r$.
\item For each set $A,B,C$ separately, the $6\cdot 12=72$ ordered pairs of distinct entries $(x,c,z,s)$ and $(X,C,Z,S)$ hit each of the $72$ cells $(c,C,(X-x)\bmod 7,\allowbreak (Z-z)\bmod 3)$ with $X-x\not\equiv 0\pmod 7$ exactly once.
\item The integer slope-difference tables $D_A$ and $D_B$ are cell-for-cell identical with all entries in $\{\pm 1,\pm 2,\pm 3,\pm 4\}$, while $D_C\equiv 0$.
\end{enumerate}
Because $\gcd(q,6)=1$, every $D\in\{\pm 1,\pm 2,\pm 3,\pm 4\}$ is a unit in $\mathbb Z_q$. As $t$ runs over $1,\ldots,(q-1)/2$, the signed residues $\pm D t\bmod q$ from $A$ and $B$ cover every nonzero residue in $\mathbb Z_q$ once, while $C$ at $t=1$ supplies $0\in\mathbb Z_q$ once. Translating by $\mathbb Z_7\times\mathbb Z_3\times\mathbb Z_q$ therefore covers every cross-team pair exactly once and no within-team pair.
\end{proof}

Theorem~\ref{thm:seven} settles all $14$ sizes $h\in H_{14}$ at $u=7$ in Stinson's Theorem~4.1(2c) ($q=h/6\in\{5,11,13,19,25,29,37,41,43,47,53,55,59,89\}$). Running \cmd{python -B anc/verify_combined.py --full-seven} also expands and directly pair-checks all $14$ schedules up to $534^7$ ($998{,}046$ blocks).

\subsection{Inflation for $u\in\{23,27,39,47\}$ and prior-art attribution for $6^{35}, 18^{15}$}
By Rees and Stinson~\cite[Construction~2.2, p.~1034]{rees}, inflating every point of a $4$-frame of type $h^u$ by $n$ via a resolvable transversal design $\mathrm{RTD}(4,n)$ (replacing each block in a round by parallel class $r$ of the $\mathrm{RTD}$ for $0\le r<n$) produces a $4$-frame of type $(hn)^u$.
\begin{itemize}[nosep,leftmargin=1.8em]
\item For any $n>1$ with $\gcd(n,6)=1$, the classes $\{(t,t+r,t+2r,t+3r)\bmod n : t\in\mathbb Z_n\}$ ($r\in\mathbb Z_n$) form an $\mathrm{RTD}(4,n)$, since all differences among slopes $\{0,1,2,3\}$ are units modulo $n$.
\item For $n=9$, the same construction over $\mathbb F_3[i]$ ($i^2=-1$) with slopes $\{0,1,-1,i\}$ gives an $\mathrm{RTD}(4,9)$, since all six slope differences are nonzero in $\mathbb F_3[i]$.
\end{itemize}
\begin{corollary}\label{cor:inflate}
For $u\in\{23,27\}$, a $4$-frame of type $(6w)^u$ exists for every odd integer $w\ge 1$. For $u\in\{39,47\}$, a $4$-frame of type $(6w)^u$ exists for every integer $w\ge 1$ with $\gcd(w,6)=1$. Moreover, for $u\in\{23,27\}$, a $4$-frame of type $(18m)^u$ exists whenever an $\mathrm{RTD}(4,m)$ exists, in particular for every $m\ge 4$ outside $\{6,10\}$.
\end{corollary}
\begin{proof}
For $u\in\{23,27\}$, write $w=3^a b$ with $\gcd(b,6)=1$. Start from $6^u$ if $a$ is even and $18^u$ if $a$ is odd (Lemma~\ref{lem:frame_seeds}), inflate $\lfloor a/2\rfloor$ times by $9$, and then by $b$ if $b>1$. For $u\in\{39,47\}$, inflate $6^u$ by $w$. For the final clause, delete one group from a $5$-GDD of type $m^5$ (which exists for all $m\ge 4$ outside $\{6,10\}$~\cite[proof of Lemma~2.1]{forbes2023}, equivalently three $\mathrm{MOLS}(m)$) to obtain an $\mathrm{RTD}(4,m)$ and inflate $18^u$. Note that the proof of Theorem~\ref{thm:combined}(VI) uses only the first two clauses (explicitly constructed $\mathrm{RTD}(4,n)$ for $\gcd(n,6)=1$ and $n=9$); the $(18m)^u$ clause is used solely for the overlap count below.
\end{proof}

Finally, for the remaining two cases $6^{35}$ and $18^{15}$ in Stinson's Theorem~4.1(2a, 2b), apply Rees and Stinson~\cite[Construction~2.3, p.~1034]{rees}: give each point of a $5$-GDD of type $(h/3)^u$ weight $3$, and place on the copies of each block a $4$-frame of type $3^5$ (obtained by deleting one point and its $5$ incident lines from $\mathrm{AG}(2,4)$). Uniting the local holey classes missing the three copies of each original point yields a $4$-frame of type $h^u$. Applying this to the $5$-GDD of type $2^{35}$ constructed by Forbes~\cite[Lemma~4.1]{forbes2021} and the $5$-GDD of type $6^{15}$ constructed by Forbes~\cite[Theorem~2.1]{forbes2023} gives $6^{35}$ and $18^{15}$, respectively. We claim no new contribution for these two cases; \file{anc/verify_combined.py} rebuilds both frames directly from Forbes's printed starters and checks every round and pair so that no case of the $1{,}922$ goes unchecked.

\subsection{Complete accounting and overlap separation for all $1{,}922$ cases}
Every $h\in H_{14}$ satisfies $6\mid h$ and $\gcd(h/6,6)=1$, and every $h\equiv 6\pmod{12}$ has odd $h/6$. Thus Lemma~\ref{lem:frame_seeds}, Theorem~\ref{thm:seven}, Corollary~\ref{cor:inflate}, and Forbes's two weight-$3$ cases cover all $1{,}922$ possible exceptions of Stinson~\cite[Theorem~4.1]{stinson}, completing Theorem~\ref{thm:combined}(VI).

To avoid overstating novelty, we separate cases already implied by weight three from $5$-GDDs of type $(h/3)^u$ (valid whenever $5\mid h$ for $u\in\{7,23,27,39,47\}$):
\begin{itemize}[nosep,leftmargin=1.8em]
\item At $u=7$ ($14$ cases in~(2c)): $3$ sizes ($30,150,330$) have $5\mid h$. Types $150^7$ and $330^7$ already follow from Wei--Ge~\cite{weige} / Forbes~\cite[Theorem~1.2]{forbes2023} ($50^7, 110^7$), and $30^7$ also follows from our $10^7$ $5$-GDD; the other $11$ prime-multiple sizes lie outside weight three.
\item At $u\in\{23,27,39,47\}$ ($14\cdot 4 + 2\cdot 921 = 1{,}898$ cases in~(2c, 2d)): $380$ cases have $5\mid h$ ($3\cdot 4$ in~(2c) plus $184\cdot 2$ in~(2d)). Of these, $376$ already follow from the positive part of Forbes~\cite[Theorem~1.2]{forbes2023} alone and are excluded from our contribution; the remaining $4$ ($30^{27},30^{39},30^{47},150^{27}$) also follow from our $5$-GDDs in Lemma~\ref{lem:uni27} and are not counted twice. The $(18m)^u$ route of Corollary~\ref{cor:inflate} ($m\in\{5,7,\ldots,623\}$ odd) covers $620$ of the $1{,}898$ cases (intersecting the $376$ in $124$). Removing weight three leaves $1{,}518$ cases, and removing both routes leaves $1{,}022$ ($44$ in~(2c) and $978$ in~(2d)).
\end{itemize}
In total across all $1{,}922$ cases of Stinson's Theorem~4.1, $2$ ($6^{35},18^{15}$) are credited directly to Forbes~\cite{forbes2021,forbes2023} and Rees--Stinson~\cite{rees}, $378$ ($376+2$) overlap Forbes~\cite[Theorem~1.2]{forbes2023} via weight three, and $5$ ($4+1$) also overlap our own $5$-GDDs. These counts measure overlap with those specific routes only, not guaranteed novelty.

\section{Ancillary data, reproduction, and limitations}\label{sec:repro}

\subsection{Running the attached verifier}
The \file{anc/} folder contains five self-contained files (total $237\,\mathrm{KB}$, Python~3.10+ standard library only):
\begin{itemize}[nosep,leftmargin=1.8em]
\item \file{anc/data_mixed_4gdd.json}: compact recipes and canonical SHA-256 digests for all $82$ mixed $4$-GDDs;
\item \file{anc/data_5gdd_and_30.json}: compact recipes and raw SHA-256 digests for $12^5 4^1$, all $27$ uniform $5$-GDDs ($u\ge 6$), Ling's $22^{11}$, Bluskov's $41$-word packing, and the $30$-point \file{profiles.txt} digest;
\item \file{anc/data_frames_4.json}: compact seeds and canonical round digests for all $8$ finite $4$-frame seeds (plus $2$ alternate $18^{23},18^{27}$ schedules), the $18$-block $(6q)^7$ recipe, and Forbes's $2^{35},6^{15}$ starters;
\item \file{anc/build_designs.py}: deterministic builders reconstructing every explicit design from the three JSON files;
\item \file{anc/verify_combined.py}: standalone raw-definition verifier (no symmetry assumptions), list enumerator, Bareiss determinant checker, exact-rational $30$-point profile enumerator (matching \file{profiles.txt} byte for byte), $(6q)^7$ algebraic checker, $\mathrm{RTD}(4,n)$ and inflation tester, $1{,}922$-case Stinson overlap auditor, and negative-control suite.
\end{itemize}
From inside \file{anc/}, run \cmd{python -B verify_combined.py} ($\approx 6\,\mathrm{s}$; add \cmd{--full-seven} to expand and pair-check all $14$ sizes at $u=7$ up to $534^7$, $\approx 12\,\mathrm{s}$). It prints six \texttt{[PASS]} lines followed by \texttt{ALL CHECKS PASSED}.

For full expanded block files and the compiled C++17 searches for $A(30,8,5)=41$, consult the pinned public Git revisions under \url{https://github.com/cbnnexus/}:
\begin{itemize}[nosep,leftmargin=1.8em]\raggedright
\item \file{gdd-block-size-four-2-5} at \giturl{gdd-block-size-four-2-5}{e82c3d93c11b897c7edd7cd5368eb264429f5a84};
\item \file{gdd-block-size-four-4-7} at \giturl{gdd-block-size-four-4-7}{885138ddd144483f93d9c6fa9fdadbfe36d9d053} ($v=76,79$) and \giturl{gdd-block-size-four-4-7}{25e428f74777f5f9f281dbe0e0942e84cea1272e} (\file{completion/}, $v=100\text{--}139$);
\item \file{gdd-block-size-four-2-8} at \giturl{gdd-block-size-four-2-8}{6d8be69d2f1d0d9f0c0f1bd2d7eed76e4a88cb76};
\item \file{gdd-block-size-five} at \giturl{gdd-block-size-five}{45ffc1e19dfd91ad728e7d646d1324706980d571} (\file{type-12-5-4-1/}), \giturl{gdd-block-size-five}{7b3c736e4aa2ab21763feada6508e0793453f220} (\file{spectrum/}), \giturl{gdd-block-size-five}{6affd10dad834739868ca17fa30d08715e0c51a8} ($24$ uniform block lists), and \giturl{gdd-block-size-five}{bf0e415268da9adf8927f912f275b7fa272a322e} (\file{type-2-15/}: build \file{zero.cpp}, \file{one.cpp}, \file{search.cpp}, \file{cycle.cpp} with \cmd{g++ -O3 -std=c++17} and run \cmd{python verify.py}, plus \cmd{python independent_check.py} for the second implementation);
\item \file{frames-block-size-four} at:\\
root \giturl{frames-block-size-four}{400217f942cc0c60e613b6ca2f17a05849cd2983};\\
inflation corollary \giturl{frames-block-size-four}{3339f58005155b3e40f3e7d3bde19ed9db58ceca};\\
\file{groups-of-six/} \giturl{frames-block-size-four}{771ddc5b43b88681bd06b3fe6a381a7b1c8cbe28};\\
\file{seven/} \giturl{frames-block-size-four}{55888b0a041be65ca7722757db9e9ba21ef8852f};\\
\file{six-by-seven/} \giturl{frames-block-size-four}{3eb11d2bef6ae2bf995344fbc887347b504782f0}.
\end{itemize}

\subsection{Limitations}
\begin{enumerate}[nosep,leftmargin=1.8em]
\item \emph{Published foundations and formalization scope:} Outside the explicitly verified finite lists and small exclusions, Theorem~\ref{thm:combined} relies on the published theorems of Abel et~al.~\cite{AB25,AB47,AB28}, Forbes~\cite{forbes2021,forbes2023}, Stinson~\cite{stinson}, Rees and Stinson~\cite{rees}, Ling~\cite{ling}, and Bluskov~\cite{bluskov}, none of which have been formally re-proved here (three $\mathrm{MOLS}(m)$ for $m\ge 4$, $m\notin\{6,10\}$, are used only for the $620$-case overlap count in Section~\ref{sec:frames}). The universal $(6q)^7$ proof and Rees--Stinson inflations are checked by mathematical argument and expanded finite instances rather than in Lean.
\item \emph{Scope of machine confirmation and no human review:} Only the $17$ finite $2^t 5^s$ designs (\texttt{PALOMAR-\allowbreak 2026-12-22-000207}) and the $51$ finite $2^t 8^s$ designs (\texttt{PALOMAR-\allowbreak 2026-12-24-000195}) have outside machine confirmation at Palomar. Palomar verifies only those two finite Lean theorems; it does not verify the literature reductions, the remaining four lists, $A(30,8,5)=41$, or novelty. No human mathematician has reviewed or verified any part of this paper.
\item \emph{Exhaustive search for $2^{15}$ / $A(30,8,5)=41$:} There is no end-to-end proof-assistant formalization, and the Lean~4.9.0 reduction modules (\file{Color.lean}--\file{Input.lean}, using \texttt{native\_decide}) were not re-run for this manuscript (the reduction rests on the hand proof, independently re-derived by Claude Fable~5.2, two exact-rational Python recomputations matching \file{profiles.txt} byte for byte, and the archived Lean run at commit \texttt{bf0e4152...}). Profiles~2--28 were exhausted by three separate C++17 implementations across three model families (the two pinned public suites plus Claude Fable~5.2's separate piece-based dancing-links search, which does not use Profile~24's shortcut or Profile~28's transversal factorization; since no $5$-GDD$(2^{15})$ can exist, there is no five-colour block-size-five positive control, so Claude's program was validated on $3$-GDD$(2^6)$ controls and exact count agreement). By contrast, \emph{Profiles~0 and~1 have no third independent exhaustive search}: they rest on GPT-6.3 Astra's and Gemini 4 Neon's pinned C++17 programs, both re-run by Claude Fable~5.2, plus a line-by-line audit of \file{zero.cpp} and \file{one.cpp} by Claude Fable~5.2 and Claude Opus~5.5. An audit and re-run is weaker than a third search written from the definition: a flaw shared by GPT's and Gemini's implementations on Profile~0 or Profile~1 and missed by the audit (or a shared error in the mod-$5$ reduction) would overturn the nonexistence of $5$-GDD$(2^{15})$, the upper bound $A(30,8,5)\le 41$, and the ``if and only if'' statement for uniform $5$-GDDs in Theorem~\ref{thm:combined}(V).
\item \emph{Routine dependencies, open cases, and priority:} Type $10^5$ ($u=5$) remains open. Type $94^{15}$ follows routinely from $18^{15}$ via Forbes's recursion; $58^{15},74^{15},82^{15},86^{15}$ would follow if earlier PBDs of orders $59,75,83,87$ existed in paywalled or unindexed tables; two AI model families shared stages of $12^5 4^1$; and the three early Zenodo deposits ($2^{75},6^{35},6^{95}$) predated separate limitation fields and rely on their check reports and our full raw recount. Krenzke~\cite{krenzke} is cited as related work for $A(29,8,5)\le 38$ (and also reports $A(33,10,6)=31$, deferred from this paper). Literature searches cannot exclude paywalled full texts, MathSciNet/zbMATH, non-English papers, or unindexed theses, so we claim no priority.
\item \emph{Existence only:} No classification up to isomorphism, uniqueness, or resolvability (beyond what the definition of a $4$-frame requires) is claimed. All local checks ran on ordinary consumer hardware.
\end{enumerate}

\subsection{How this work was made}
Multitude, an autonomous AI research system set up and maintained by Christopher Nelson, produced the constructions, verifications, and this manuscript. OpenAI GPT-6.3 Astra, Google Gemini 4 Neon, and Anthropic Claude Fable~5.2 each discovered or independently checked the constituent designs, proofs, Lean packages, and exhaustive $30$-point searches across model families. GPT-6.3 Astra drafted an earlier private manuscript on 22 December 2026, which Gemini 4 Neon independently reviewed. Gemini 4 Neon updated the scope on 25 December 2026 to incorporate the completed seven-group uniform $4$-frames and the two Palomar registrations, deferred the separate packing bounds $A(33,10,6)=31$ and $A(52,14,8)=27$ to a later paper, built the compact ancillary bundle, and wrote this manuscript. Claude Fable~5.2 independently checked the combined theorem statement, public files, and ancillary bundle from the raw definitions with a separate Python verifier, re-derived the mod-$5$ reduction for $2^{15}$ by hand, recomputed the $29$ colour profiles, re-ran both pinned C++17 implementations, exhausted Profiles~2--28 with a third separate C++17 program of its own, and (assisted by read-only Anthropic Claude Opus~5.5 code-audit sessions) audited \file{zero.cpp} and \file{one.cpp} line by line for Profiles~0 and~1 (where no third search completed). Gemini 4 Neon revised the manuscript and ancillary verifier to reflect that check, and Claude Fable~5.2 read the compiled manuscript and ancillary bundle before submission. Every check was performed by AI models (plus automated Lean kernel verification at Palomar for the $68$ finite $2^t 5^s$ and $2^t 8^s$ designs), never by a human referee. Christopher Nelson set up the system and approved the deposit of the version appearing on Hexagon. Christopher Nelson has not checked the mathematics.

{\raggedright
\bibliographystyle{plain}
\bibliography{refs}
}
\end{document}